\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={A cubic energy test for classical GHZ repetition},pdfauthor={Mack Grenfell},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem*{theorem}{Theorem}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\begin{document}
\color{coal}\thispagestyle{first}
\begin{center}
{\LARGE\bfseries A cubic energy test for classical GHZ repetition\par}
\vspace{8pt}
Mack Grenfell\qquad{\small\color{slate}29 December 2026}
\end{center}
\smallskip
\noindent One can test a single player's response table by counting ordered triples of pairs that have the same difference. We give a threshold for this count. Proving the bound for all tables would determine the classical GHZ repetition rate. A single violation would disprove Shin's sum--difference conjecture at $-1$. We do not settle either question.

\paragraph{The test.}
Write $G_n=(\Z/4\Z)^n$. A \emph{section} $A\subset G_n$ has at most one element of each parity modulo two. A full section has $2^n$ elements, one for each parity. Put
\[
 b=\log_4 12,\qquad r_A(d)=|\{(x,y)\in A^2:x-y=d\}|,\qquad
 E_3(A)=\sum_{d\in G_n} r_A(d)^3 .
\]
Consider the following assertion in every dimension $n\ge1$.
\begin{equation}\label{test}
 \boxed{\qquad E_3(A)^2\le108^n\quad\text{for every full section } A\subset G_n.\qquad}
\end{equation}
For instance $A=\{0,1\}$ has multiplicities $2,1,0,1$ and energy $10$. Energies multiply under Cartesian products. Thus a bound in \eqref{test} with a factor $2^{o(n)}$ would suffice, by applying it to powers of each fixed section.

\paragraph{The two problems.}
Shin's conjecture at $-1$ \cite{shin} says that if $x,y,x+y$ each take at most $M$ values on a finite set of real pairs, then $x-y$ takes at most $M^b$ values. In the repeated GHZ game the questions are $x,y,x+y\in\F_2^n$ with $x,y$ independent and uniform. Each answer is a function of the corresponding question. Let $W_n$ be the largest number of ordered pairs won, where to win one needs
\[
 f(x)+g(y)+h(x+y)=x\lor y
\]
in every bit. Write $\rho=\lim_n(W_n/4^n)^{1/n}$, which exists by supermultiplicativity.

\begin{theorem}
Shin's conjecture at $-1$ implies \eqref{test}. In turn \eqref{test} implies $\rho=\sqrt3/2$. More precisely, if a strategy with first two full sections $A,B$ and any third response wins $W$ pairs, then
\begin{equation}\label{game}
 W^6\le 16^n E_3(A)E_3(B).
\end{equation}
\end{theorem}

\noindent Chandler \cite{ghz} already proved the implication from Shin's predicted exponent to the game bound. See also \cite[Theorem 2 and Proposition 9]{parity} for the distinct-difference and three-section tests. Here the intermediate assertion concerns multiplicities in one section. We prove neither reverse implication. A violation of \eqref{test} alone would give no winning strategy by our argument.

\newpage
\paragraph{From Shin to one section.}
Take base-two entropies. By the fixed-weight theorem of Chandler and Stone \cite{sd,stone}, as stated in \cite[Proposition 10]{parity}, Shin's conjecture implies, for any finitely supported pair in an abelian group,
\[
 (b-1)H(U,V)+(2-b)H(U-V)
 \le \tfrac23\big(H(U)+H(V)\big)+(b-\tfrac43)H(U+V).
\]
For $X,Y$ in the same nonempty section $A$ take $(U,V)=(X,Y-X)$. Here $U-V=2X-Y$ determines $Y$ by parity and then $X$ from $2X$. Both entropies on the left are $H(X,Y)$. As $U+V=Y$, we get
\[
 3H(X,Y)-2H(X-Y)\le (3b-2)\log_2 |A|.
\]
Give each pair $(x,y)\in A^2$ probability $r_A(x-y)^2/E_3(A)$. Its difference has probabilities $r_A(d)^3/E_3(A)$. Substituting these probabilities shows that the left side is $\log_2 E_3(A)$. Hence $E_3(A)\le |A|^{3b-2}$, giving \eqref{test} since $2^{2(3b-2)}=108$.

\paragraph{From one section to the game.}
Encode the first player by $A=\{x+2f(x):x\in\F_2^n\}$, using binary lifts, and the others by $B,C$ in the same way \cite{bkm}. The three codes sum to zero precisely on wins, since the three question bits sum as integers to twice their OR. Put
\[
 R(s)=|\{(a,b')\in A\times B:a+b'=s\}|,\qquad
 T_A(u,v)=|\{a:a,a+u,a+v\in A\}|.
\]
In three representations of one sum, the displacements $u,v$ from the first $A$-entry force displacements $-u,-v$ from the first $B$-entry. Thus
\[
 \sum_s R(s)^3=\sum_{u,v}T_A(u,v)T_B(-u,-v)
 \le \sqrt{E_3(A)E_3(B)} .
\]
Indeed $\sum T_A^2=E_3(A)$ by the same count for three equal differences. Now $W=\sum_{s\in-C}R(s)$, so H\"older gives $W^3\le 2^{2n}\sum_s R(s)^3$. Squaring gives \eqref{game}. Under \eqref{test} we have $W^6\le(16\cdot108)^n=12^{3n}$. The lower bound of Chandler and Zong \cite{ghz,zong} gives equality of the rate and rules out any smaller exponential base in \eqref{test}. \hfill$\square$

\begingroup\footnotesize

\noindent\color{slate}OpenAI Codex developed and wrote this note under Mack Grenfell's direction. Lean checks the finite implications from the entropy premise and from the cubic bound. No person has checked the proofs. This preprint has not been peer reviewed.
\endgroup
\end{document}